\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,microtype,geometry,xcolor}
\usepackage[unicode,colorlinks=true]{hyperref}
\definecolor{ink}{RGB}{24,49,68}
\definecolor{link}{RGB}{13,83,105}
\definecolor{accent}{RGB}{0,97,92}
\definecolor{slate}{RGB}{68,86,99}
\definecolor{russet}{RGB}{151,63,23}
\hypersetup{linkcolor=link,citecolor=link,urlcolor=link,
  pdftitle={Logarithmic-width transformations of one-factorizations of complete graphs},pdfauthor={longjia X},
  pdfsubject={Mathematics preprint. Generated with AI assistance. Not peer reviewed.},
  pdfkeywords={One-factorization, edge coloring, reconfiguration, spectral gap.},bookmarksopen=true}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathcal F}

\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\ind}{\mathbf 1}
\newcommand{\ctr}{\chi'_{\mathrm{trans}}}
\newcommand{\paperdoi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\smallhead}[1]{\par\medskip\noindent\textbf{#1.}\enspace\ignorespaces}
\newcommand{\status}{Generated with AI assistance \enspace$\cdot$\enspace Not peer reviewed}
\makeatletter
\def\ps@research{\def\@oddhead{\vbox{\hbox to\textwidth{\sffamily\footnotesize\color{slate}Logarithmic-width transformations of one-factorizations\hfil longjia X}\vskip3pt\hrule height .35pt}}\let\@evenhead\@oddhead
\def\@oddfoot{\hbox to\textwidth{\sffamily\footnotesize\color{slate}Preprint\enspace$\cdot$\enspace30 December 2026\hfil\thepage}}\let\@evenfoot\@oddfoot}
\def\ps@opening{\ps@research\let\@oddhead\@empty\let\@evenhead\@empty}
\renewcommand\section{\@startsection{section}{1}{0pt}{-3ex plus -.8ex minus -.2ex}{1.2ex plus .25ex}{\normalfont\large\bfseries\color{ink}}}
\renewcommand\subsection{\@startsection{subsection}{2}{0pt}{-2.5ex plus -.7ex minus -.2ex}{.85ex plus .2ex}{\normalfont\normalsize\bfseries\color{ink}}}
\makeatother
\title{Logarithmic-width transformations of one-factorizations of complete graphs}
\author{longjia X}
\date{30 December 2026}
\begin{document}
\ifdefined\localfontmaps
  \pdfmapfile{+cm.map}\pdfmapfile{+cmextra.map}
  \pdfmapfile{+symbols.map}\pdfmapfile{+latxfont.map}
\fi
\thispagestyle{opening}
\begin{center}
{\LARGE\bfseries\color{ink}Logarithmic-width transformations of\\[2pt]one-factorizations of complete graphs\par}
\vspace{10pt}{\large longjia X\par}
\vspace{5pt}{\sffamily\small\color{accent}\status\par}
\end{center}
\medskip
\begin{quotation}\small\noindent\textbf{Abstract.}\enspace
A move on a one-factorization replaces some of its perfect matchings by a new partition of the same edges into perfect matchings. We prove that any two one-factorizations of $K_n$, for even $n$, can be joined by $O(1+(n/\log n)^2)$ moves, each involving $O(\log n)$ matchings. More generally, for a $d$-regular graph of even order $n$ with all nontrivial adjacency eigenvalues bounded in absolute value by $\rho d$, where $\rho<1/12$ is fixed, we obtain width $O_\rho(m)$ and length $O(1+(d/m)^2)$ for $m$ at least a sufficiently large multiple of $\log n$. The proof samples matchings independently at the two endpoints, extracts a common regular subgraph, and uses its factorization to join three shorter problems. Completion by one vertex gives the same logarithmic bound for optimal edge colorings of odd complete graphs.

\medskip\noindent\textit{Keywords.}\enspace One-factorization, edge coloring, reconfiguration, spectral gap.\\
\textit{2020 Mathematics Subject Classification.}\enspace 05C70, 05C15, 05C50.
\end{quotation}

\section{The width of a transformation}\label{sec:main}

A \emph{one-factorization} of a graph is a partition of its edges into
perfect matchings. In a \emph{move of width at most $B$} we select at
most $B$ matchings and repartition their union into perfect matchings.
The number of selected matchings is determined by the degree of their
union, so the move is reversible. Vertices keep their names throughout.

Kaski, de Souza Medeiros, \"Osterg{\aa}rd and Wanless~\cite[p.~23]{Kaski}
asked for local operations that connect any two one-factorizations of
a complete graph while changing only a small proportion of the
structure at a time. The proportion in the following theorem tends to
zero. We allow every refactorization of the selected union.

\begin{theorem}\label{thm:complete}
For even $n\ge2$, any two one-factorizations of $K_n$ can be joined by
a sequence of $O(1+(n/\log n)^2)$ moves of width $O(\log n)$.
The same bounds hold with specified color names at both endpoints.
\end{theorem}

A move involves at most $Bn/2$ edges of $K_n$, a fraction at most
$B/(n-1)$. Every intermediate state is a one-factorization. If the
factors have names, we reuse the selected names, one on each replacement
factor. The bounds concern the length of an existing path. They give no
running time for finding a path or mixing time for a random walk.

\subsection{The edge chromatic transformation index}

For a graph $G$, consider its proper edge colorings with a fixed palette
of $\chi'(G)$ colors. The index $\ctr(G)$ of Asratian and
Casselgren~\cite{AC} is the least $B\ge2$ such that all these colorings
are connected by steps changing at most $B$ color classes. Each step
must preserve properness and use the same palette. When $G$ is $d$-regular
and one-factorizable, every color class of an optimal coloring is a
perfect matching. The permitted steps are then precisely the named
moves above.

\begin{corollary}\label{cor:index}
For every $r\ge2$,
\[
       \ctr(K_{2r-1})=\ctr(K_{2r})=O(\log r).
\]
At every fixed width the corresponding graphs of optimal colorings are
isomorphic. The transformation length in Theorem~\ref{thm:complete}
also applies at odd orders.
\end{corollary}

This gives an estimate for complete graphs in Problem~1.3
of~\cite{AC}. The general constant-bound question in Problem~1.4 has
a negative answer by Kuroki and Ohsugi~\cite[Theorem~1.4]{KO}. Their
examples are regular simple graphs. Whether a constant suffices for
complete graphs is left open by our estimates. Width two permits
switching arbitrary collections of alternating cycles in two factors.
Such moves need not connect the state space even after quotienting by
isomorphism~\cite[Theorem~1]{Kaski}. We return to lower bounds in
Section~\ref{sec:complete}.

\subsection{A spectral version with a width parameter}

All graphs below are finite, simple and undirected. For a regular graph
$G$ on $n$ vertices write $A_G$ for its adjacency matrix, $d$ for its
degree, $J$ for the all-ones matrix, and
\[
       \lambda(G)=\norm{A_G-dJ/n}.
\]
Here and throughout, $\norm{\cdot}$ is the Euclidean operator norm.
For a regular graph this is the norm of $A_G$ on the orthogonal
complement of the all-ones vector. In particular the least eigenvalue
is controlled as well. All logarithms are natural.

\begin{theorem}\label{thm:main}
Fix $0\le\rho<1/12$. There is a positive integer $C=C(\rho)$ with
the following property. Let $G$ be a $d$-regular graph of even order
$n$, with $d\ge1$ and $\lambda(G)\le\rho d$. Given two
one-factorizations and an integer $m\ge C\lceil\log(2n)\rceil$, there
is a transformation of width at most $B=32m$ and length at most
\[
                         1+2(d/m)^2 .
\]
For specified color names at most $2\lceil d/B\rceil$ additional moves
suffice, with no increase in width.
\end{theorem}

The existence of the input factorizations is automatic for sufficiently
large $d$ by the following result, also used on three auxiliary graphs.

\begin{theorem}[Ferber, Frederickson, Mao, Yepremyan and Zhu
{\cite[Corollary~1.4]{FFMYZ}}]\label{thm:ff}
There is an integer $d_0\ge1$ such that every $r$-regular graph $Q$ of
even order with $r\ge d_0$ and $\lambda(Q)\le r/12$ has a
one-factorization.
\end{theorem}

\subsection{Proof outline}
Choose a small proportion $x$ of the factors from each endpoint,
independently. Write $X,Y$ for the two unions. Their intersection need
not be regular. We find a spanning regular subgraph $Z\subseteq X\cap Y$
of degree close to $x^2d$ such that $Z,X-Z,Y-Z$ all have factorizations.
Use the same factors on $Z$ at both ends. The transformation then
splits into subproblems on $X$, $G-Z$ and $Y$. Their ideal degree
ratios are $x,1-x^2,x$. The sum of the squares of these ratios is
$1+x^4$. This small excess is the reason for varying $x$ with the
degree and using a correction term in the induction on the path length.

\section{Sampling factors at two endpoints}\label{sec:sample}

Put $k=\lceil\log(2n)\rceil$. We first record an elementary norm bound
to make clear where independence is used.

\begin{lemma}[Sampling bound]\label{lem:moment}
Let $d\ge k$ and let $M_1,\ldots,M_d$ be fixed real symmetric
$n\times n$ matrices of norm at most one. For independent Bernoulli
variables $\xi_i$ of mean $x$ put $W=\sum_i(\xi_i-x)M_i$ and
$L=8\sqrt{dk}$. Then
\[
                   \Pr\{\norm W>L\}\le n\,16^{-k}.
\]
\end{lemma}
\begin{proof}
Expand $\mathbb E\operatorname{tr}(W^{2k})$ as a sum over words of
length $2k$. Any index appearing once makes the corresponding expectation
zero. There remain at most $k$ distinct indices in each contributing
word. The absolute trace of a product of the matrices is at most $n$,
and the scalar multipliers have absolute value at most one. For a word
with $j$ distinct indices, choose the positions of first appearances,
assign their indices, and fill the remaining positions in at most
$j^{2k-j}$ ways. This gives
\[
 \mathbb E\operatorname{tr}(W^{2k})
 \le n\sum_{j=1}^k \binom{2k}{j}d^j j^{2k-j}
 \le n4^k(dk)^k.
\]
Indeed, $d^j j^{2k-j}\le(dk)^k(k/d)^{k-j}$. Symmetry gives
$\norm W^{2k}\le\operatorname{tr}(W^{2k})$. Markov's inequality
and $L^{2k}=(64dk)^k$ prove the claim.
\end{proof}

For a graph $Q$ let $\Delta_Q$ be the diagonal matrix of its degrees.
If $Q$ is regular, write $d_Q$ for that common degree. All subgraphs
in the proof have the original vertex set. Intersections, differences
and disjoint unions refer to edge sets.

\begin{lemma}\label{lem:samples}
Let $\F,\F'$ be one-factorizations of a $d$-regular graph $G$ of order
$n$, with $d\ge k$. For $0<x<1$, put $D=x^2d$ and $L=8\sqrt{dk}$.
There are unions $X$ of factors of $\F$ and $Y$ of factors of $\F'$
such that, with $H=X\cap Y$,
\begin{align}
 \norm{A_X-xA_G},\ \norm{A_Y-xA_G} &\le L,\label{eq:xy}\\
 |d_X-xd|,\ |d_Y-xd| &\le L,\label{eq:degrees}\\
 \norm{A_H-x^2A_G},\ \norm{\Delta_H-DI}&\le 2L.\label{eq:intersection}
\end{align}
\end{lemma}
\begin{proof}
Independently sample each factor in each of the two lists with probability
$x$. Apply Lemma~\ref{lem:moment} to each list of matching adjacency
matrices. The resulting bounds~\eqref{eq:xy} imply~\eqref{eq:degrees}
by testing on the all-ones vector.

Condition now on $X$. Restrict each factor of $\F'$ to its edges in $X$.
These partial matchings partition $X$. Both their adjacency matrices
and their diagonal degree matrices are symmetric contractions.
The sampling decisions on $\F'$ are still independent. Two more
applications give
\[
 \norm{A_H-x A_X}\le L,\qquad \norm{\Delta_H-x d_X I}\le L.
\]
These bounds have the same failure estimates for every $X$. The sum of
the four failure probabilities is at most $4n16^{-k}<1$. On simultaneous
success, the triangle inequality gives~\eqref{eq:intersection} with
$(1+x)L\le2L$. This argument allows dependence among edges of $H$.
\end{proof}

\section{Extracting a regular spanning subgraph}\label{sec:regular}

We use Tutte's factor theorem~\cite{Tutte} in the formulation of
Tang and Zhang~\cite[Lemma~2.4]{TZ}, with the two sets interchanged.
For disjoint vertex sets $S,T$, let $e_H(S,T)$ count edges between
them and let $q(S,T)$ count components $U$ of $H-(S\cup T)$ for which
$c|U|+e_H(U,S)$ is odd. For an integer $c\ge2$ there is a spanning
$c$-regular subgraph of $H$ if and only if, for all such $S,T$,
\begin{equation}\label{eq:tutte}
 q(S,T)\le c|T|+\sum_{u\in S}\bigl(d_H(u)-c\bigr)-e_H(S,T).
\end{equation}

\begin{lemma}\label{lem:regular}
Let $H$ have even order $n$ and suppose that for some $D,L$ with
$D\ge1000L$ and $L\ge20$,
\[
       \norm{\Delta_H-DI}\le 2L,\qquad
       \norm{A_H-DJ/n}\le D/12.
\]
Put $c=\lfloor D-4L\rfloor$. There is a spanning $c$-regular subgraph
$Z\subseteq H$ with $\norm{A_H-A_Z}\le7L$.
\end{lemma}
\begin{proof}
For $1\le |U|\le n/2$, the indicator vector of $U$ gives
\[
 \ind_U^{\mathsf T}A_H\ind_U\le D|U|^2/n+(D/12)|U|.
\]
The left side counts internal edges twice. Subtracting from the
sum of degrees on $U$ yields
\begin{equation}\label{eq:cut}
 e_H(U,V\setminus U)\ge (D-2L-D/2-D/12)|U|\ge 0.40D|U|.
\end{equation}
In particular $H$ is connected. Put $s=|S|$, $t=|T|$, $z=s+t$. When
$z=0$, the only component has $cn$ even, so $q(S,T)=0$. Assume $z>0$.
At most one component of $H-(S\cup T)$ has more than $n/2$ vertices.
All edges leaving any other component go to $S\cup T$. Together their
boundaries use at most $(D+2L)z$ edges. By~\eqref{eq:cut}, the total
order of those smaller components is at most $3z$. Thus
\begin{equation}\label{eq:q}
                         q(S,T)\le 1+3z .
\end{equation}

Write $R$ for the right side of~\eqref{eq:tutte}. We have
$D-5L\le c\le D-4L$ and $d_H(u)-c\ge2L$ for every vertex.
If $t\le s/4$, the bound $e_H(S,T)\le(D+2L)t$ gives
\[
 R\ge 2Ls-7Lt\ge Ls/4\ge 1+3z,
\]
since $s\ge1$, $z\le5s/4$ and $L\ge20$.

If $t>s/4$, then $s<4t$ and $s+t\le n$ imply $s\le4n/5$.
Using the two indicator vectors and the norm hypothesis,
\[
 e_H(S,T)\le Dst/n+(D/12)\sqrt{st}
          \le(4/5+2/12)Dt\le0.98Dt.
\]
Consequently $R\ge(0.02D-5L)t\ge0.015Dt\ge1+3z$, as
$D\ge20000$, $t\ge1$ and $z<5t$. In both cases~\eqref{eq:q}
proves~\eqref{eq:tutte}, and $c\ge2$. For the resulting $Z$, the
maximum degree of $H-Z$ is at most $(D+2L)-(D-5L)=7L$. Its adjacency
norm is at most its maximum degree.
\end{proof}

\section{A common set of factors}\label{sec:bridge}

We now fix $\rho$ as in Theorem~\ref{thm:main} and choose explicit
constants. They are used to leave slack at each recursive step.
Put
\[
 \delta=\tfrac1{12}-\rho,\qquad b=\tfrac18,\qquad K=16384,\qquad
 C=\left\lceil\max\left\{128(d_0+2),
        \left(\frac{800(K+1024)}{\delta}\right)^2\right\}\right\rceil .
\]
Keep $n,k,m$ fixed throughout the recursion, with $m\ge Ck$.
For a current graph $G$ of degree $d$ put
\[
 \sigma=\frac d m,\qquad L=8\sqrt{dk},\qquad
 \eta=8\sqrt{k/m}\le\frac{\delta}{100(K+1024)}<10^{-6}.
\]
In particular $L/d=\eta\sigma^{-1/2}$. To allow sampling errors, the
induction will use the following weaker spectral hypothesis whenever
$\sigma\ge1$.
\begin{equation}\label{eq:invariant}
            \lambda(G)\le \rho d+K L\sigma^{1/5}.
\end{equation}
It holds at the root. If $\sigma\le32$, we can refactor all edges at
once. Henceforth suppose $\sigma>32$. Choose
\begin{equation}\label{eq:x}
         x=b\sigma^{-1/10},\qquad D=x^2d=\frac{m}{64}\sigma^{4/5}.
\end{equation}
Then $0<x\le1/8$, $x\sigma>2$, $D\ge2(d_0+2)$, $d\ge k$ and
$L\ge20$. We will use
\begin{equation}\label{eq:slack}
 \frac{L}{D}=64\eta\sigma^{-3/10}\le10^{-3},
 \qquad \frac{K L\sigma^{1/5}}{d}=K\eta\sigma^{-3/10}\le K\eta.
\end{equation}

\subsection{Three factorizable graphs}
Apply Lemma~\ref{lem:samples} to the two current factorizations.
By~\eqref{eq:intersection}, \eqref{eq:invariant} and~\eqref{eq:slack},
\[
 \norm{A_H-DJ/n}
 \le x^2\lambda(G)+2L
 \le\bigl(\rho+(K+128)\eta\bigr)D<D/12 .
\]
Lemma~\ref{lem:regular} supplies $Z\subseteq H$ of degree
$c=\lfloor D-4L\rfloor\ge d_0$ with
\begin{equation}\label{eq:z}
                 \norm{A_Z-x^2A_G}\le 7L+2L=9L .
\end{equation}
For a regular graph $Q$ we have
$\lambda(Q)=\norm{\Pi A_Q\Pi}$, where $\Pi=I-J/n$. Projecting
in~\eqref{eq:z} removes the all-ones direction. Thus
\begin{align*}
 \lambda(Z)&\le x^2\lambda(G)+9L\\
 &\le \rho c+K\eta D+(9+5\rho)L\\
 &\le \rho c+(K+640)\eta D\le c/12 .
\end{align*}
Indeed $c\ge D/2$ and $2(K+640)\eta<\delta$.

Set $a=x-x^2\ge x^2$. The degree $r=d_X-c$ of $X-Z$ satisfies
$r\ge ad+3L\ge D$. Combining~\eqref{eq:z} with~\eqref{eq:xy} by the triangle
inequality and then projecting gives
\[
 \lambda(X-Z)\le a\lambda(G)+10L
      \le\rho r+(K+640)\eta r\le r/12 .
\]
The same calculation holds for $Y-Z$. The three graphs $Z,X-Z,Y-Z$
are simple and regular of even order, with degrees at least $d_0$.
By Theorem~\ref{thm:ff} choose factorizations
$\mathcal Z,\mathcal U,\mathcal V$ of these graphs, respectively.
We use one fixed choice of $\mathcal Z$ at both ends.

\subsection{How to combine the smaller transformations}

Let $\F_X$ and $\F'_Y$ be the sampled sets of factors. Put
$\mathcal L=\F\setminus\F_X$ and $\mathcal R=\F'\setminus\F'_Y$.
The intermediate factorizations of $G$ are
\[
 \mathcal A=\mathcal L\cup\mathcal U\cup\mathcal Z,\qquad
 \mathcal B=\mathcal R\cup\mathcal V\cup\mathcal Z.
\]
The table gives the exact endpoints of the three recursive calls.
\begin{center}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lllll@{}}
\toprule
Stage & Graph & Initial factors & Final factors & Fixed factors\\
\midrule
$\F\to\mathcal A$ & $X$ & $\F_X$ & $\mathcal U\cup\mathcal Z$ & $\mathcal L$\\
$\mathcal A\to\mathcal B$ & $G-Z$ & $\mathcal L\cup\mathcal U$
  & $\mathcal R\cup\mathcal V$ & $\mathcal Z$\\
$\mathcal B\to\F'$ & $Y$ & $\mathcal V\cup\mathcal Z$ & $\F'_Y$ & $\mathcal R$\\
\bottomrule
\end{tabular}
\end{center}

\begin{lemma}[Lifting paths]\label{lem:lift}
If the three transformations in the table have width at most $B$ and
lengths $t_1,t_2,t_3$, then $\F$ can be transformed into $\F'$ with
width at most $B$ in $t_1+t_2+t_3$ moves.
\end{lemma}
\begin{proof}
In each stage adjoin the fixed factors to every state of the given
path. They partition the complementary edge set, so the augmented states
are one-factorizations. The adjoined factors never change within that
stage. The last state of each of the first two stages equals the first
state of the next one. Concatenation proves the claim.
\end{proof}

In particular no single move is used to create $\mathcal A$ or
$\mathcal B$. Every actual move is made in a terminal subproblem.

\section{The recursive bounds}\label{sec:induction}

\subsection{Preservation of the spectral hypothesis}
Let $Q$ be one of $X,Y,G-Z$. Put $d'=d_Q$, $r=d'/d$,
$\sigma'=r\sigma$ and $L'=8\sqrt{d'k}=\sqrt r L$.
Equations~\eqref{eq:xy}, \eqref{eq:degrees} and~\eqref{eq:z} yield
\[
\begin{array}{cclc}
 Q & a &\text{range of }r &\norm{A_Q-aA_G}\\ \hline
 X,Y & x & x-L/d\le r\le x+L/d &\le L\\
 G-Z & 1-x^2 & 1-x^2+4L/d\le r\le1-x^2+5L/d &\le 9L .
\end{array}
\]
In both cases $0.99a\le r<1$ by~\eqref{eq:slack}. Also $a\ge x$,
so $\sigma'\ge0.99x\sigma>1$. In particular every recursive call
strictly reduces the degree while remaining in the induction range.

Projecting and using $|ad-d'|\le5L$ gives
\[
 \lambda(Q)\le a\lambda(G)+9L
 \le\rho d'+(aK\sigma^{1/5}+10)L .
\]
Since $L'(\sigma')^{1/5}=L\sigma^{1/5}r^{7/10}$, it suffices for
the next instance of~\eqref{eq:invariant} to show
\begin{equation}\label{eq:gap}
          K\sigma^{1/5}(r^{7/10}-a)\ge10 .
\end{equation}

When $a=x$, we have
\[
 r^{7/10}-x\ge x^{7/10}(0.99-b^{3/10})\ge0.4x^{7/10}.
\]
The left side of~\eqref{eq:gap} is at least
$0.4Kb^{7/10}\sigma^{13/100}\ge0.4Kb>10$.
When $a=1-x^2$, we have $r\ge a$. Concavity gives
$(1-u)^{3/10}\le1-3u/10$ for $0\le u\le1$, whence
\[
 r^{7/10}-a\ge a^{7/10}(1-a^{3/10})
 \ge (1-b^2)\,3x^2/10.
\]
The left side of~\eqref{eq:gap} is now at least
$0.3K(1-b^2)b^2>10$. This proves the spectral claim.

\subsection{The length estimate}
For $u\ge1$ define
\[
                        P(u)=u^2-\tfrac12 u^{9/5}.
\]
Then $P(u)\ge u^2/2$ and $0\le P'(u)\le2u$. First ignore sampling and
rounding errors. The inequality $1-(1-v)^{9/5}\le(9/5)v$ for
$0\le v\le1$ gives
\begin{equation}\label{eq:potential}
\begin{aligned}
&\frac{P(\sigma)-2P(x\sigma)-P((1-x^2)\sigma)}{\sigma^2}\\
&\quad=-x^4+\tfrac12\sigma^{-1/5}
             \bigl[2x^{9/5}+(1-x^2)^{9/5}-1\bigr]\\
&\quad\ge -x^4+\sigma^{-1/5}(x^{9/5}-0.9x^2)\\
&\quad\ge (1-0.9 b^{1/5}-b^{11/5})x^{9/5}\sigma^{-1/5}\\
&\quad\ge \tfrac1{256}\sigma^{-19/50}.
\end{aligned}
\end{equation}
Indeed $x^{11/5}\sigma^{1/5}=b^{11/5}\sigma^{-1/50}\le b^{11/5}$.
The coefficient in parentheses exceeds $1/4$ and
$b^{9/5}\ge b^2=1/64$. This explains the choice of the two exponents
in~\eqref{eq:x} and in $P$.

Write $\sigma_1,\sigma_2,\sigma_3$ for the actual degree ratios to
$m$ in the order $X,G-Z,Y$. The actual and ideal arguments of $P$
are all in $[1,\sigma]$. The sum of absolute errors in the three
arguments is at most $7\sigma L/d$. The resulting loss on the left
of~\eqref{eq:potential} is at most
\[
 \frac{2\sigma\cdot7\sigma L/d}{\sigma^2}
      =14\eta\sigma^{-1/2}
      <\tfrac1{256}\sigma^{-19/50}.
\]
Hence
\begin{equation}\label{eq:subadd}
                    \sum_{i=1}^3 P(\sigma_i)\le P(\sigma).
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
First disregard the color names. We prove by strong induction on the
degree that $2P(\sigma)$ moves of width at most $32m$ suffice under
\eqref{eq:invariant} whenever $\sigma\ge1$. For $1\le\sigma\le32$
one move suffices and $2P(\sigma)\ge1$. For $\sigma>32$ use the three
subproblems of Section~\ref{sec:bridge}. Their degrees decrease, they
satisfy~\eqref{eq:invariant}, and their ratios exceed one. By induction
and Lemma~\ref{lem:lift} the total length is at most
$2\sum_i P(\sigma_i)\le2P(\sigma)\le2\sigma^2$ by~\eqref{eq:subadd}.
If $\sigma<1$ at the root, use one move. This proves the stated bound
for unnamed factors.

Starting with a named factorization, assign the selected color names
bijectively to the replacement factors at each step. At the end it
remains to realize a permutation of the color names. Every permutation
is a product of two involutions. On each cycle, label the positions
by $\Z_\ell$ and write $i\mapsto i+1$ as $i\mapsto-i$ followed by
$i\mapsto1-i$. Do this on all cycles at once. Each involution consists
of at most $\lfloor d/2\rfloor$ disjoint transpositions. In a single
move exchange the names on at most $B/2$ pairs of factors. As $B$ is
even, at most $2\lceil d/B\rceil$ moves suffice.
\end{proof}

\section{Consequences for complete graphs}\label{sec:complete}

\begin{proof}[Proof of Theorem~\ref{thm:complete}]
For even $n$, a one-factorization exists by the usual cyclic
construction. On $\{\infty\}\cup\Z_{n-1}$ the factor indexed by $a$
pairs $\infty$ with $a$ and pairs $a+t$ with $a-t$ for
$1\le t\le(n-2)/2$. Each finite edge has a unique midpoint since $n-1$
is odd. The adjacency matrix of $K_n$ acts as $-I$ on the orthogonal
complement of the all-ones vector. Hence $\lambda(K_n)=1\le(n-1)/24$
for even $n\ge26$. Take $\rho=1/24$ and $m=C\lceil\log(2n)\rceil$
in Theorem~\ref{thm:main}. The color-name correction is absorbed in
the length bound. The finitely many smaller orders allow one move of
width $n-1$.
\end{proof}

\begin{proposition}[Completion]\label{prop:completion}
For $r\ge2$, adjoining one fixed vertex gives a bijection from
optimal edge colorings of $K_{2r-1}$ to optimal edge colorings of
$K_{2r}$ with the same color names. For any two colorings it preserves
exactly the set of colors on which they differ.
\end{proposition}
\begin{proof}
Write $n=2r-1$. Each color on $K_n$ covers at most $(n-1)/2$ edges,
so at least $n$ colors are necessary. Deleting one vertex from a
one-factorization of $K_{n+1}$ attains this bound. In every optimum
each color therefore misses exactly one vertex. Each vertex also
misses just one color because it has $n-1$ incident edges. Add a new
vertex $\infty$ and join it to each old vertex in the color missing
there. This produces a one-factorization and is inverse to deletion.
An unchanged color class has the same missing vertex, so its completion
is unchanged. Any change on an old edge persists after completion.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:index}]
At a fixed width, two named colorings are adjacent if they differ in
at most that many color classes. Proposition~\ref{prop:completion}
preserves this condition in both directions. The transformation graphs
are isomorphic, so their connectivity thresholds and path distances
agree. Apply Theorem~\ref{thm:complete}.
\end{proof}

\subsection{Small orders and a lower bound}
\begin{proposition}\label{prop:small}
The index is two for $2\le n\le4$, four for $n=5,6$, and at least
three for $n\ge7$.
\end{proposition}
\begin{proof}
Use the lower bound two in the definition and the uniqueness of the
unnamed factorizations of $K_2$ and $K_4$. Color names can be permuted
by transpositions. For $K_3$ use Proposition~\ref{prop:completion}.

Two edge-disjoint perfect matchings of $K_6$ form a six-cycle. Its
complement is a triangular prism. A perfect matching in the prism
uses one or three edges joining the triangles. Using all three leaves
two odd cycles, so each factor in a factorization of the prism must
use one. That edge determines the other two edges uniquely, and these
three choices give the unique factorization. Thus any two disjoint
factors in $K_6$ determine the full unnamed factorization.

There are $15$ perfect matchings, each disjoint from $8$ others.
Indeed each of its three edges occurs in two other matchings, and
distinct matchings cannot share two edges. On the fixed vertex set
there are consequently $(15\cdot8/2)/\binom52=6$ unnamed
factorizations. Each matching lies in $8/4=2$ of them. A pair of
distinct factorizations shares at most one factor, and
$\binom62=15$ shows that each pair shares exactly one.
A move involving at most three colors preserves two factors and hence
cannot change the unnamed factorization. Conversely, align the name of
the shared factor by a transposition, then refactor the four remaining
colors to match the target. This gives four at orders six and five.

For even $n>8$, two factors form disjoint even cycles. Repartitioning
their union exchanges the colors on some subset of those cycles.
The union stays fixed, so these exchanges may be made one at a time.
After passage to isomorphism classes each such step is a factor switch
or leaves the class unchanged. The disconnection theorem
of~\cite[Theorem~1]{Kaski} rules out connectivity at width two.
For $n=8$, the cyclic construction above is perfect. By translation
and nonzero scaling modulo seven it suffices to test factors zero and
one, which give the cycle
$\infty,0,2,5,4,3,6,1,\infty$.
Thus a width-two move only exchanges names. In contrast, the seven
nonzero translations on $\mathbb F_2^3$ form a factorization with two
squares in every two-color union. This proves the lower bound for eight.
The odd orders follow by completion.
\end{proof}

\smallhead{Independent finite check}
One can test the named transformation graph directly. At each of
orders five and six, list the fifteen matchings of maximum size, select
every five-element subset covering the edge set, then order each
resulting partition in all $5!$ ways. The six partitions give $720$
named states. The supplement compares all $\binom{720}{2}=258840$
pairs of distinct states at both orders, tracking the set of changed
colors under completion. The distribution is the same at both orders.
\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Number of changed classes & 2 & 3 & 4 & 5\\
\midrule
Unordered pairs of states & $3\,600$ & $7\,200$ & $59\,400$ & $188\,640$\\
\bottomrule
\end{tabular}
\end{center}
At widths two and three there are six components of size $120$.
At width four there is a single component. This enumeration is
independent of the proof of Proposition~\ref{prop:small}.

\subsection{Dense regular graphs and limitations}
For a simple $d$-regular graph $G$, on the orthogonal complement of the
all-ones vector we have $A_G=-I-A_{\overline G}$. Hence
$\lambda(G)\le1+(n-1-d)=n-d$. For any fixed $0<\varepsilon<1/13$,
\[
 d\ge(12/13+\varepsilon)n
 \quad\Longrightarrow\quad
 \frac{\lambda(G)}d\le\frac{1}{12/13+\varepsilon}-1<\frac1{12}.
\]
Theorems~\ref{thm:ff} and~\ref{thm:main} therefore give existence and
logarithmic width at sufficiently large even orders in this degree
range. The constants in the argument are large. In particular the
general bound can exceed the total number of factors at moderate
orders. It remains to determine whether a bounded number of colors
suffices for all complete graphs.

\clearpage
\section*{Verification and declarations}
\smallhead{Partial Lean formalization}
Lean~4.36.0 verifies the path-lifting and concatenation argument of
Lemma~\ref{lem:lift} for exact covers in \texttt{PathLifting.lean}.
The file \texttt{Completion.lean} verifies the two inverse operations
and exact preservation of changed colors in
Proposition~\ref{prop:completion}, given the missing-color conditions
derived by counting. The sampling bound, regular subgraph argument,
spectral estimates and length induction are mathematical proofs in
the text. The main asymptotic bound has not been formalized in Lean.

\smallhead{Data and code}
The supplement contains the Lean proofs and a separate exhaustive
check of the small-order argument for $K_5$ and $K_6$. A short rational
arithmetic script checks numerical margins used in Sections~4 and~5.
No computation
is needed to infer the asymptotic estimates.

\smallhead{AI assistance and review status}
OpenAI ChatGPT and Codex assisted with the mathematical argument,
derivation and checking of inequalities, literature checks, preparation
of the English text, and generation and testing of code and Lean proofs.
This preprint has not undergone peer review.

\end{document}